\documentclass[11pt,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\N}{\mathbb N}

\newcommand{\Q}{\mathbb Q}

\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spanQ}{span_{\Q}}
\title[Deterministic word separation]{A superlogarithmic lower bound for deterministic word separation}
\author{Will Howe}
\email{howew@purdue.edu}
\author{Grant Huffman}
\email{huffma97@purdue.edu}
\author{Jensen Kohlmeyer}
\email{jenwin@purdue.edu}
\author{Liam Kruer}
\email{kruerl@purdue.edu}
\thanks{Prepared with AI assistance from OpenAI Codex in mathematical exploration,
checking, and manuscript preparation.}
\date{November 7, 2026}

\begin{document}
\begin{abstract}
Let $S(n)$ be the maximum, over distinct binary words of length $n$, of the
least number of states in a complete deterministic finite automaton that
accepts exactly one of them. We prove
$S(n)\geq(1-o(1))\log n\log\log n$.
The main step is a common word of length
$\exp(O(\sqrt{k}\log k))$ that, after suitable powering of the generators,
reaches the sink components of every transformation pair on $k$ states and
attains minimum rank on each sink. This transfers the balanced positive
permutation identities of Xu and Regan to the full transformation monoid
without changing their leading logarithmic length. The conclusion concerns
deterministic automata; it makes no assertion about nondeterministic separators.
\end{abstract}
\maketitle

\section{Statement and conventions}

All logarithms are natural. A word acts on states in written order:
$q\cdot uv=(q\cdot u)\cdot v$. The same convention is used for products of
transition matrices. Thus a transformation matrix $T$ has one entry $1$ in
each row, and $Tv$ is the indicator of the inverse image of the subset
whose indicator is $v$.

Write $T_k$ for the monoid of all transformations of a $k$-element set.
A binary identity for $T_k$ is a pair of distinct words whose evaluations
agree for every choice of the two generators in $T_k$. An identity is
\emph{balanced} if the two words have the same number of occurrences of each
letter. In particular, they have the same length.

\begin{theorem}\label{thm:main}
For every sufficiently large integer $k$ there are distinct balanced binary
words $u_k,v_k$ which form an identity for $T_k$ and satisfy
\begin{equation}\label{eq:length-main}
 \log |u_k|=\log |v_k|\leq (1+o(1))\frac{k}{\log k}
 \qquad(k\longrightarrow\infty).
\end{equation}
Consequently, for complete deterministic binary automata,
\begin{equation}\label{eq:separation}
 S(n)\geq(1-o(1))\log n\log\log n.
\end{equation}
In particular $S(n)$ is not $O(\log n)$.
\end{theorem}

The correspondence between transformation identities and deterministic
word separation is standard; see Bulatov, Karpova, Shur, and Startsev
\cite{BKSS}. We use the following established input, keeping its
permutation hypothesis explicit.

\begin{theorem}[Xu--Regan, Theorem A.1 of \cite{XR}]\label{thm:permutation}
There are distinct balanced positive binary identities $p_k=q_k$ for the
symmetric group on $k$ points such that
$\log |p_k|\leq(1+o(1))k/\log k$.
\end{theorem}

The proof below establishes the transformation-monoid extension. It does
not infer a lower bound for deterministic automata merely from a lower
bound for permutation automata. Nor does it infer any lower bound for
nondeterministic automata, whose transitions need not be functions.

\section{Powering and averaging}

Fix $k\geq4$, a permutation $X$, and an arbitrary transformation $Y$ on
$Q=\{1,\ldots,k\}$. Put
\begin{equation}\label{eq:power}
 L=k\prod_{p\leq\sqrt{k}}p^{\lfloor\log k/\log p\rfloor},
 \qquad A=X^L,\quad B=Y^L,
\end{equation}
where the product is over primes. There are at most $\sqrt{k}$ factors,
each at most $k$, so
$\log L=O(\sqrt{k}\log k)$.

\begin{lemma}\label{lem:gating}
Every cycle of $A$ or $B$ has length $1$ or a prime exceeding $\sqrt{k}$.
There are at most $\sqrt{k}$ nontrivial cycles of either transformation.
Moreover $B(Q)$ is precisely the cyclic set of $B$, and $B$ is a
permutation on $B(Q)$.
\end{lemma}
\begin{proof}
A cycle of a transformation on $k$ points has length $d\leq k$.
Every prime-power divisor of $d$ with prime at most $\sqrt{k}$ divides $L$.
There can be at most one prime divisor greater than $\sqrt{k}$, and its
exponent is one. The cycles of the $L$th power therefore have lengths $1$
or that remaining prime. Each nontrivial cycle uses more than $\sqrt{k}$
points. Finally every transient path of $Y$ has length less than $k\leq L$.
Thus $Y^L$ maps every point onto a cycle of $Y$, and its restriction to
that cyclic set is a permutation. This is also its own cyclic set.
\end{proof}

The \emph{type} of $(A,B)$ consists of the two multisets of cycle lengths,
including fixed points. Only $k^{O(\sqrt{k})}$ types occur: each list of
nontrivial cycles has at most $\sqrt{k}$ entries in $\{1,\ldots,k\}$, and
each number of fixed points has at most $k+1$ choices. All random choices
below depend only on this type.

For every distinct nontrivial cycle length $d$ of $A$, choose independently
a uniform integer in $\{0,\ldots,d-1\}$, add these integers, and add an
independent uniform integer in $\{0,\ldots,k-1\}$. Call the result $a$.
Define $b$ in the same way using the cycle lengths of $B$, then add $1$.
All choices for $a$ and $b$ are independent. Since the sum of the distinct
cycle lengths is at most $k$, we have $0\leq a<2k$ and $1\leq b\leq2k$.
The residue of $a$ modulo every $A$-cycle length is uniform; the same
holds for $b$ modulo every $B$-cycle length.

\begin{lemma}\label{lem:interval}
There are intervals $I,J$ of $k$ consecutive integers, with $I\subseteq\N$
and $J\subseteq\{1,2,\ldots\}$, such that
\begin{equation}\label{eq:atom}
 \Pr(a=i)\geq k^{-2}\quad(i\in I),\qquad
 \Pr(b=j)\geq k^{-2}\quad(j\in J).
\end{equation}
\end{lemma}
\begin{proof}
Before the last uniform summand, either sum is supported on at most $k$
integers. A most probable value has probability at least $1/k$.
Adding the last uniform summand supplies the required interval, each
point having probability at least $1/k^2$. The additional $1$ in $b$
makes its interval positive.
\end{proof}

Let $\overline A=\mathbb E A^a$ and $\overline B=\mathbb E B^b$.
The first matrix averages uniformly on each $A$-orbit. The second sends
each point uniformly onto the cyclic $B$-orbit containing its $B$-image.
An independent random block has word and matrix
\begin{equation}\label{eq:block}
 B^bA^a,\qquad P=\mathbb E(B^bA^a)=\overline B\,\overline A.
\end{equation}
A block has at most $4k$ letters.

\section{Sink components and stationary denominators}

A \emph{sink} is a sink strongly connected component of the directed
graph with edges $x\to Ax$ and $x\to Bx$. Sinks are closed under both
letters and are unions of $A$-orbits.

\begin{lemma}\label{lem:sink-prefix}
For every type there is a word of length $k^{O(\sqrt{k})}$ sending every
state into a sink, simultaneously for all labeled pairs of that type.
\end{lemma}
\begin{proof}
After one random block, conditional on the current $A$-orbit, the point
is uniform on that orbit. On these orbits consider the quotient chain
that starts with this uniform distribution and applies a block.
Each positive transition has probability at least $1/k^2$: choose a
point in the initial $A$-orbit and a point in the relevant cyclic
$B$-orbit. The quotient graph includes every edge induced by $B$ between
$A$-orbits, because the average on a cyclic $B$-orbit includes the first
$B$-image. Consequently every quotient vertex has a path to a sink.

Every singleton $A$-orbit reached after a block is a cyclic point of $B$.
Indeed, the last $A$-rotation cannot enter an $A$-fixed point from a
different point. If that point is $B$-fixed it is already a singleton
sink. Otherwise it lies on a nontrivial $B$-cycle. Suppose a quotient
path enters this singleton and then leaves it. The entering transition
and the leaving transition use the same cyclic $B$-orbit, so the
predecessor can reach the successor in one block. The intermediate
singleton can be deleted. A shortest path therefore has no intermediate
singleton. With at most $\sqrt{k}$ nontrivial $A$-orbits, it has at most
$\lceil\sqrt{k}\rceil+1$ edges.

It follows that, from any state, at most
$H=\lceil\sqrt{k}\rceil+2$ blocks reach a sink with probability at least
$p=k^{-2(\lceil\sqrt{k}\rceil+1)}$. Sinks are absorbing. After $t$ such
windows the failure probability is at most $(1-p)^t\leq e^{-pt}$.
There are at most $k^{2k}$ labeled pairs and $k$ starting states per
pair. Choose $t>p^{-1}\log(k^{2k+1})$. A union bound gives a positive
probability of success in every case, hence a common word. Its length
$4kHt$ is $k^{O(\sqrt{k})}$.
\end{proof}

Fix a sink $K$. The quotient chain just used is irreducible on its
$A$-orbits, since their graph is the quotient of the strongly connected
union graph. Each positive transition into an orbit produces a uniform
point of that orbit. Starting from any state, one block first produces
such a uniform distribution. These facts show that $P$ is irreducible
on the states of $K$ as well.

We recall directly why this gives a unique positive stationary row
probability $\mu$. Cesaro averages of any row probability have a
convergent subsequence, and a limit is stationary. If any of its
coordinates is positive, stationarity and irreducibility propagate
positivity to every coordinate. A column satisfying $Pf=f$ attains its
maximum on a nonempty set closed under every positive transition;
irreducibility forces that set to be all of $K$. Thus the right kernel
of $P-I$ is one-dimensional. Equality of row and column rank gives the
same statement for the left kernel, proving uniqueness. Since the last
averaging operation is $\overline A$, the measure $\mu$ is uniform on
each $A$-orbit and $\mu A=\mu$.

\begin{lemma}\label{lem:denominator}
On every sink the coordinates of $\mu$ are rational with a common
positive denominator $D\leq k^{C\sqrt{k}}$, for an absolute constant $C$.
\end{lemma}
\begin{proof}
The assertion is immediate for a singleton sink. In a nonsingleton sink
write $A_i$ for the $A$-orbits and $B_l$ for the cyclic $B$-orbits.
Let $w_i$ be the weight of each point of $A_i$ under $\mu$, and let $z_l$
be the weight of each point of $B_l$ after applying $\overline B$.
Set
\[
 n_{li}=|B_l\cap A_i|,\qquad
 m_{il}=|\{x\in A_i:Bx\in B_l\}|.
\]
Stationarity and normalization are exactly
\begin{align}
 |A_i|w_i&=\sum_l n_{li}z_l,\label{eq:stat1}\\
 |B_l|z_l&=\sum_i m_{il}w_i,\label{eq:stat2}\\
 \sum_i|A_i|w_i&=1.\label{eq:stat3}
\end{align}

An $A$-fixed point in this sink cannot be transient for $B$: it would
have no incoming $B$-edge, by Lemma~\ref{lem:gating}, and no incoming
$A$-edge other than its loop. It also cannot be $B$-fixed, since then
it would itself be a sink. Hence it lies on a nontrivial $B$-cycle, and
\eqref{eq:stat1} identifies its $w_i$ with the corresponding $z_l$.
If $B_l$ is a singleton, its point is in a nontrivial $A$-orbit.
Furthermore no singleton $A$-orbit has this $B$-basin, since all those
points lie on nontrivial $B$-cycles. Equation~\eqref{eq:stat2} therefore
expresses this $z_l$ as an integer combination of the $w_i$ belonging to
nontrivial $A$-orbits.

Eliminate both kinds of singleton variable using these formulas. At
most $2\sqrt{k}$ variables remain. All equations have integer
coefficients bounded by $O(k^2)$ and right sides $0$ or $1$.
Conversely a solution of the reduced system reconstructs a solution
of \eqref{eq:stat1}--\eqref{eq:stat3}. That system has a unique solution,
by the uniqueness of $\mu$ and the definition of the intermediate
measure. Thus a square nonsingular subsystem can be selected.
Hadamard's determinant inequality bounds its determinant in absolute
value by $k^{C\sqrt{k}}$. Cramer's rule gives this determinant as a
common denominator of the remaining variables. The eliminated
variables are integer combinations of them, so the same denominator
works for every coordinate of $\mu$.
\end{proof}

\section{A short common minimum-rank word}

Continue on a fixed sink and regard $A,B$ as rational linear operators
on columns. Define
\begin{equation}\label{eq:U0}
 U_0=\{v\in\Q^K:\ \mu B^bA^av=\mu v
       \text{ for all }a\geq0,\ b\geq1\}.
\end{equation}
It is a linear subspace invariant under $A$ and $A^{-1}$, because
$\mu A=\mu$ and $A$ has finite order. Let $U_\infty$ be the largest
subspace of $U_0$ invariant under both $A$ and $B$. Equivalently,
$v\in U_\infty$ if and only if $Tv\in U_0$ for every word $T$.
For $v\in U_\infty$, both letters preserve $\mu v$ and keep $v$ in
$U_\infty$. The assertion for $B$ follows by setting $a=0,b=1$ in
\eqref{eq:U0}.

\begin{lemma}\label{lem:interval-test}
It suffices in \eqref{eq:U0} to test $a\in I$ and $b\in J$ from
Lemma~\ref{lem:interval}. The operators $A^a$, $a\in I$, span all
nonnegative powers of $A$. The operators $B^b$, $b\in J$, span all
positive powers of $B$.
\end{lemma}
\begin{proof}
The minimal polynomial of the invertible operator $A$ has nonzero
constant term and degree at most $|K|\leq k$. The resulting recurrence
expresses every power of $A$ in the span of any $k$ consecutive powers.
For $B$, its action on the linear image $E=B\Q^K$ is invertible:
Lemma~\ref{lem:gating} gives $\rank B^2=\rank B$, and hence
$B|_E:E\to E$ is bijective. Its minimal polynomial again has degree at
most $k$ and nonzero constant term. Multiplying its recurrence by an
initial positive power of $B$ proves the claim about positive powers.

For completeness the subtraction of the constant $\mu v$ in
\eqref{eq:U0} respects these recurrences. The constant column
$\mathbf1$ is fixed by $A$ and by $B$ and belongs to $E$.
Both relevant minimal polynomials therefore vanish at $1$.
For fixed $a$, the sequence
$\mu B^bA^av-\mu v$ satisfies the recurrence for $B|_E$ for $b\geq1$.
Its vanishing on $J$ forces vanishing for all positive $b$, by extending
the recurrence in both directions. For each such $b$, the recurrence
for $A$ extends vanishing from $I$ to all $a\geq0$.
\end{proof}

\begin{lemma}\label{lem:closure}
If $v\notin U_\infty$, there is a product of at most
$\lceil\sqrt{k}\rceil+1$ blocks $B^bA^a$, with $a\in I,b\in J$, which
sends $v$ outside $U_0$. The empty product is allowed.
\end{lemma}
\begin{proof}
Put $W_0=\spanQ\{A^av:a\geq0\}$. Given the $A$-invariant space $W_i$,
let $V_{i+1}$ be its closure under all nonnegative powers of $B$, and
let $W_{i+1}$ be the closure of $V_{i+1}$ under $A$.
Every $V_{i+1}$ is $B$-invariant. If $W_{i+1}=W_i$ the construction
has stabilized at a space invariant under both letters.

The rational representation of $A$ is semisimple: its minimal
polynomial divides $t^d-1$ for some $d$, which has no repeated roots
in characteristic zero. A cycle of prime length $p$ contributes one
trivial factor and one irreducible factor with minimal polynomial
$1+t+\cdots+t^{p-1}$; its irreducibility follows from Eisenstein's
criterion after replacing $t$ by $t+1$. Thus the entire representation has at most
$\sqrt{k}$ nontrivial simple factors, counted with multiplicity.
If $W_{i+1}/W_i$ contains only trivial factors, $A$ acts as the identity
on that quotient. Hence
$(A-I)V_{i+1}\subseteq W_i\subseteq V_{i+1}$.
This makes $V_{i+1}$ already $A$-invariant, so
$W_{i+1}=V_{i+1}$ and the construction has stabilized. Every other
growth step uses a nontrivial factor. There are therefore at most
$\lceil\sqrt{k}\rceil+1$ rounds before stabilization.

The stabilized space is the smallest $A,B$-invariant space containing
$v$. If it were contained in $U_0$, then $v\in U_\infty$.
Thus some spanning word produced within these rounds sends $v$
outside $U_0$. Its outermost $A$ power can be deleted, using the
$A$-invariance of $U_0$ and its inverse. Delete identity $B$ powers
and combine neighboring $A$ powers. The result has at most the stated
number of positive $B$ runs. By Lemma~\ref{lem:interval-test}, expand
each $A$ power in the powers from $I$ and each positive $B$ power in
the powers from $J$. If every resulting word sent $v$ into $U_0$,
linearity would put the original word there too. At least one
resulting product has the required property.
\end{proof}

\begin{lemma}\label{lem:stable-word}
For every type there is a word $V$ of length $k^{O(\sqrt{k})}$ such
that, on each sink of every pair of that type, every column of $V$
belongs to $U_\infty$.
\end{lemma}
\begin{proof}
Starting at the indicator $v_0$ of any subset of the sink, take
independent blocks $M_t=B^{b_t}A^{a_t}$ and put $v_{t+1}=M_{t+1}v_t$.
All $v_t$ remain indicators. Set $Z_t=\mu v_t$ and $F_t=Z_t^2$.
Stationarity gives $\mathbb E(Z_{t+1}\mid v_t)=Z_t$ and therefore
\begin{equation}\label{eq:variance}
 \mathbb E(F_{t+1}-F_t\mid v_t)
   =\operatorname{Var}(Z_{t+1}\mid v_t)\geq0.
\end{equation}
If $v_t\notin U_0$, Lemma~\ref{lem:interval-test} supplies a pair from
$I\times J$ for which $Z_{t+1}\ne Z_t$. Its probability is at least
$k^{-4}$, and its difference has absolute value at least $1/D$ by
Lemma~\ref{lem:denominator}. Thus the right side of
\eqref{eq:variance} is at least $k^{-4}D^{-2}$.

If $v_t\notin U_\infty$, Lemma~\ref{lem:closure} reaches such a drift
point along at most $\lceil\sqrt{k}\rceil+1$ blocks, each with
probability at least $k^{-4}$. In a horizon
$H=\lceil\sqrt{k}\rceil+2$, the expected gain in $F$ is consequently
at least $\eta=k^{-C_1\sqrt{k}}$ for an absolute $C_1$.
Unused steps have nonnegative drift. The subspace $U_\infty$ is
absorbing for these operations.

Let $q_j$ be the probability of being outside $U_\infty$ after $j$
horizons. Since $0\leq F\leq1$, telescoping the horizon gains gives
$\eta\sum_{j=0}^{h-1}q_j\leq1$. The sequence $q_j$ is nonincreasing,
so $q_h\leq1/(h\eta)$. With $h\geq2/\eta$ the probability of
remaining outside is at most $1/2$, uniformly over the starting
indicator. Repeating this experiment $s$ times makes it at most
$2^{-s}$, by conditioning at the start of each experiment.

There are at most $k^{2k}$ labeled pairs, at most $k$ sinks per pair,
and at most $2^k$ subsets per sink. Choosing
$s>\log_2(k^{2k+1}2^k)$ and applying a union bound gives a single
sequence that sends every such indicator into its respective
$U_\infty$. Its number of letters is $4kHhs=k^{O(\sqrt{k})}$.
If the sampled blocks are $M_1,\ldots,M_t$, take the forward word
$V=M_t\cdots M_1$. This order is essential: its column action is
exactly the successive inverse-image experiment. In particular every
singleton indicator, hence every column of $V$, is stable.
\end{proof}

For a sink $K$, let $r_K$ denote the minimum rank of any word restricted
to $K$, including the empty word.

\begin{lemma}\label{lem:minrank}
The word of Lemma~\ref{lem:stable-word} has rank $r_K$ on every sink
to which that lemma applies.
\end{lemma}
\begin{proof}
For a column $v$ of $V$, stability implies $\mu Tv=\mu v$ for every
word $T$. Since $\mu$ is strictly positive and these columns are
indicators, $Tv$ is nonzero exactly when $v$ is nonzero.
Thus $TV$ and $V$ have the same number of nonzero columns and hence
the same transformation rank on $K$. If a word $T$ had rank smaller
than $\rank(V|_K)$, then
$\rank((TV)|_K)\leq\rank(T|_K)<\rank(V|_K)$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:common-word}
There are words $R,V$, depending only on $k$, of length
$k^{O(\sqrt{k})}$ such that, for every powered pair $(A,B)$ in
\eqref{eq:power}, $R$ sends all states into sinks and $V$ has minimum
rank on every sink. With $W=RV$ and $S=W(Q)$, both $AW$ and $BW$
restrict to permutations of $S$.
\end{proposition}
\begin{proof}
Concatenate the words of Lemma~\ref{lem:sink-prefix} over all types
to obtain $R$. Once a state has entered a sink, all later letters
keep it there. Concatenate the words of Lemma~\ref{lem:stable-word}
over all types to obtain $V$. For a fixed pair and sink, the factor
belonging to its type has rank $r_K$ by Lemma~\ref{lem:minrank}.
Composing on either side by words cannot increase that rank, and
cannot decrease it below $r_K$ by its definition. Thus $V$ has the
required rank. The number of types is $k^{O(\sqrt{k})}$, so the
length bound survives concatenation.

For each sink $K$ put $S_K=V(K)$. Since $R(K)\subseteq K$,
$W(K)\subseteq V(K)$; their cardinalities are both $r_K$, and hence
$W(K)=S_K$. Moreover $R(Q)$ is contained in the union of the sinks,
so
\begin{equation}\label{eq:image-union}
 W(Q)=\bigcup_K S_K.
\end{equation}
This equality uses the factorization $W=RV$.
Now $AW$ maps each $S_K$ into itself. Its image there is
$(WAW)(K)$, whose rank is at least $r_K$ and at most $|S_K|=r_K$.
It is therefore a bijection on $S_K$. The same argument applies to
$BW$. Since the sink images are disjoint, both macros are
permutations of all of $S$.
\end{proof}

\section{From permutations to all transformations}

\begin{proposition}\label{prop:one-permutation}
There are distinct balanced words $u,v$ of length
$\exp((1+o(1))k/\log k)$ which agree whenever the first generator is
a permutation on $k$ points and the second is an arbitrary
transformation.
\end{proposition}
\begin{proof}
Take the words $p_k,q_k$ of Theorem~\ref{thm:permutation}.
In the powered generators use the macros $0W,1W$, preceded by the
common word $W$. By Proposition~\ref{prop:common-word}, the prefix
maps into $S$ and the macros act as permutations of $S$.
A permutation identity on $k$ points holds on $S$ by adjoining fixed
points if $|S|<k$. Hence
\[
 Wp_k(0W,1W)=Wq_k(0W,1W)
\]
in every powered evaluation. The displayed literal words are distinct:
the two macros have the same length and different first letters, so
their substitution is injective; adjoining a common prefix also is
injective. They are balanced because $p_k,q_k$ are balanced and have
the same number of substituted copies of $W$.

Replace each letter by its $L$th power. This injective uniform
substitution transfers the identity from $A=X^L,B=Y^L$ to $X,Y$
and preserves balance. If $m=|p_k|$, the resulting length is
$L(|W|+m(|W|+1))$. Its logarithm is at most
\[
 (1+o(1))\frac{k}{\log k}+O(\sqrt{k}\log k)
   =(1+o(1))\frac{k}{\log k}.
\]
\end{proof}

\begin{lemma}[Cyclic-set encoding]\label{lem:anchor}
If $u=v$ is a balanced identity for pairs with the first generator a
permutation on at most $k$ points, substitute
$0\mapsto0^k$, $1\mapsto0^k1$ and append $0^k$ to both words.
The resulting words form a distinct balanced identity for $T_k$.
Their length is at most $(k+1)|u|+k$.
\end{lemma}
\begin{proof}
Let $X,Y$ be arbitrary transformations on $k$ points. The map $X^k$
sends every point into the cyclic set $C$ of $X$.
On $C$, the map $A=X^k$ is a permutation and $B=YX^k$ is a
transformation of $C$ to itself. If $h$ denotes the stated
substitution, associativity gives
\[
 h(u)(X,Y)X^k=X^k u(A,B),\qquad
 h(v)(X,Y)X^k=X^k v(A,B).
\]
The right sides agree, which proves the identity.

To see injectivity of $h$, write a word uniquely as
$0^{e_0}1\,0^{e_1}1\cdots1\,0^{e_t}$.
Its image has zero-run lengths
$k(e_0+1),\ldots,k(e_{t-1}+1),ke_t$.
These recover the original word; the case of no ones is included.
Appending a common suffix preserves distinctness by cancellation
in the free monoid. If the input counts are $c_0,c_1$, the output
counts are $k(c_0+c_1)+k$ zeros and $c_1$ ones.
Thus balance is preserved, as is the claimed length bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:one-permutation} also applies on fewer than $k$
points: extend both generators by fixed points to a $k$-element set.
Lemma~\ref{lem:anchor} now proves the identity assertion and
\eqref{eq:length-main}, since its additional logarithmic cost is
$O(\log k)$.

An identity for $T_k$ is an identity for all transformations on at
most $k$ states, by the same extension argument. Therefore its two
words finish in the same state in every complete deterministic
automaton of at most $k$ states, for every starting state and every
accepting set. No such automaton separates them.

Fix $0<\eps<1$ and put
$k=\lfloor(1-\eps)\log n\log\log n\rfloor$.
As $n\to\infty$,
$k/\log k=(1-\eps+o(1))\log n$.
Equation~\eqref{eq:length-main} gives $|u_k|=|v_k|\leq n$ for all
sufficiently large $n$. Append the same number of zeros to both
words to reach length exactly $n$. They remain distinct and form
an identity, so $S(n)>k$. Since this holds for every fixed
$\eps\in(0,1)$, it gives \eqref{eq:separation}.
\end{proof}

\end{document}